\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{listings}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Detailed Finite-Carry Proof of a Conjecture on Permutation Binomials in Characteristic Two},pdfauthor={Yi Li},pdfkeywords={permutation binomials,finite fields,Lucas theorem,finite carry proof}}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\AND}{\mathbin{\&}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\calR}{\mathcal R}

\allowdisplaybreaks[2]
\title[Proof of a conjecture on permutation binomials]{A Detailed Finite-Carry Proof of a Conjecture on\\
Permutation Binomials in Characteristic Two}
\author{Yi Li}
\thanks{Affiliation: School of Computer Science, Shanghai Jiao Tong University,\\
Shanghai 200240, China. E-mail: \texttt{yi.li@sjtu.edu.cn}.}

\begin{document}

\begin{abstract}
Let $q=2^m$, where $m\ge5$ is odd and $3\mid m$.
Tu, Zeng, Jiang and Li formulated a conjecture asserting that if a family of
Hermite-type sums $S_{r,\alpha}(y)$, attached to the binomial
$x^r(a+x^{3(q-1)})$, vanishes for every $\alpha$ with $3\mid(1+\alpha)$,
then $y^3=1$.  We give a detailed proof, including all exceptional and
boundary cases.  In fact, seven indices suffice:
$\alpha\in\{2,8,14,20,26,32,38\}$.
The first two indices reduce a hypothetical counterexample to a primitive
seventh root of unity.  Lucas's theorem then turns the remaining equations
into six-bit conditions, and an explicit finite carry elimination completes
the proof.  The paper records the complete residue tables, their derivation,
and a short SageMath verification certificate.
\end{abstract}
\maketitle

\section{Introduction and statement of the result}

Consider the binomial
\begin{equation}\label{eq:binomial}
 f(X)=X^r\bigl(a+X^{3(q-1)}\bigr)\in\F_{q^2}[X],
 \qquad q=2^m.
\end{equation}
In their study of the permutation property of~\eqref{eq:binomial},
Tu, Zeng, Jiang and Li~\cite{TZJL} reduced the remaining necessity
question, for $m$ odd and divisible by $3$, to the simultaneous vanishing
of certain sums $S_{r,\alpha}(y)$, where $y=a^{(q+1)/3}$.
They posed the following assertion as Conjecture~1 of~\cite{TZJL}.
We state it for arbitrary nonzero $y$, which is the form useful below.

\begin{theorem}[Conjecture 1 of Tu--Zeng--Jiang--Li]\label{thm:conjecture}
Let
\[
 q=2^m,\qquad m\ge5\text{ odd},\qquad 3\mid m,
\]
and let $1\le r\le q$ and $y\in\F_{q^2}^{*}$.  If
\[
 S_{r,\alpha}(y)=0
 \quad\text{for every }0\le\alpha\le q-1
 \text{ such that }3\mid(1+\alpha),
\]
then $y^3=1$.
\end{theorem}

The proof below establishes the following stronger version.

\begin{theorem}[Seven-index strengthening]\label{thm:seven}
Under the assumptions on $q,r,y$ in Theorem~\ref{thm:conjecture},
if
\begin{equation}\label{eq:seven-indices}
 S_{r,\alpha}(y)=0
 \quad\text{for }\alpha\in\{2,8,14,20,26,32,38\},
\end{equation}
then $y^3=1$.
\end{theorem}

The point is that the conclusion is uniform in $m$ and $r$.
Since $m\ge5$ is odd and divisible by $3$, necessarily $m\ge9$.
Thus all seven indices in~\eqref{eq:seven-indices} belong to the range
$0\le\alpha\le q-1$.

We proceed as follows.  Section~2 derives an exact two- or three-term
formula from the original sums.  Section~3 explains why $\alpha=2,8$
force any counterexample to be a primitive seventh root.  Section~4
establishes the six-bit residue table.  Sections~5 and~6 separately
eliminate nonboundary and boundary values of a normalized real parameter.
An appendix gives executable, exact-arithmetic certificates for the finite
calculations.

\section{Exact reduction of the sums by Lucas's theorem}

\subsection{The original notation}

Put
\begin{equation}\label{eq:M}
 M=\frac{q+1}{3}.
\end{equation}
For $0\le\alpha\le q-1$ with $3\mid(1+\alpha)$, define the integer
interval
\begin{equation}\label{eq:I}
 I_{r,\alpha}=
 [\,-r(1+\alpha)+3\alpha-3(q-1),\,-r(1+\alpha)+3\alpha\,]
\end{equation}
and let $\ell_{r,\alpha}$ be the least integer $\ell$ for which
$\ell(q+1)\in I_{r,\alpha}$.  Following equation~(6) of~\cite{TZJL},
set
\begin{equation}\label{eq:B-general}
 B_{r,\alpha}
 =q-1-\alpha+\frac{r(1+\alpha)}3+\ell_{r,\alpha}M.
\end{equation}
The reduced sum is
\begin{equation}\label{eq:S-definition}
 S_{r,\alpha}(y)
 =\sum_{t\in T_{r,\alpha}}\sum_{i=0}^{\alpha}
 \binom{\alpha}{i}
 \binom{q-1-\alpha}{tM+B_{r,\alpha}-i}
 y^{\,t-3i},
\end{equation}
where $T_{r,\alpha}=\{0,1\}$ or $\{0,1,2\}$ according as
$I_{r,\alpha}$ contains two or three multiples of $q+1$.
We interpret a binomial coefficient with an out-of-range lower argument
as zero and work in characteristic two.

For the chosen indices, write
\begin{equation}\label{eq:alpha-c}
 \alpha_c=3c-1,
 \qquad C=\{1,3,5,7,9,11,13\}.
\end{equation}
Choose $x$ uniquely by
\begin{equation}\label{eq:x}
 0\le x<M,\qquad x\equiv r-3\pmod M,
\end{equation}
and for each $c$ write
\begin{equation}\label{eq:quotient-remainder}
 cx=s_c M+w_c,\qquad s_c\in\Z,\quad 0\le w_c<M.
\end{equation}
The following exact computation is the basis of the proof.

\begin{lemma}[Exact value of $B_{r,\alpha_c}$]\label{lem:exact-B}
For every $c$ such that $0\le\alpha_c\le q-1$, one has
\begin{equation}\label{eq:B-exact}
 B_{r,\alpha_c}=B_c=
 \begin{cases}
 M-1,&w_c=0,\\
 w_c-1,&1\le w_c<M,
 \end{cases}
\end{equation}
and
\begin{equation}\label{eq:T-exact}
 T_{r,\alpha_c}=
 \begin{cases}
 \{0,1\},&w_c=0,\\
 \{0,1,2\},&w_c>0.
 \end{cases}
\end{equation}
Thus $S_{r,\alpha_c}$ has two terms exactly when $M\mid cx$.
\end{lemma}

\begin{proof}
Write $r-3=hM+x$ with $h\in\Z$.  Since $1+\alpha_c=3c$,
the upper endpoint of $I_{r,\alpha_c}$ is
\[
 -3cr+3(3c-1)=-3c(r-3)-3.
\]
Also $q-1=3M-2$, so dividing the entire interval by $3$ gives
\begin{equation}\label{eq:I-div-3}
 \frac13 I_{r,\alpha_c}
 =[\,-c(r-3)-3M+1,\,-c(r-3)-1\,].
\end{equation}
An integer multiple of $q+1=3M$ in $I_{r,\alpha_c}$ corresponds
precisely to an integer multiple of $M$ in~\eqref{eq:I-div-3}.
Using $c(r-3)=(ch+s_c)M+w_c$, the latter interval is
\[
 [\,-(ch+s_c+3)M-w_c+1,\,-(ch+s_c)M-w_c-1\,].
\]
If $w_c=0$, its only multiples of $M$ are
$-(ch+s_c+2)M$ and $-(ch+s_c+1)M$.
If $1\le w_c<M$, its only multiples of $M$ are
$-(ch+s_c+3)M$, $-(ch+s_c+2)M$ and $-(ch+s_c+1)M$.
(The endpoint inequalities are inclusive; this is why the case $w_c=0$
must be treated separately.)
It follows that
\[
 \ell_{r,\alpha_c}=
 \begin{cases}
 -ch-s_c-2,&w_c=0,\\
 -ch-s_c-3,&w_c>0.
 \end{cases}
\]
Substitution in~\eqref{eq:B-general}, with
\[
 B_{r,\alpha_c}=q-3c+cr+\ell_{r,\alpha_c}M
 =q+c(r-3)+\ell_{r,\alpha_c}M,
\]
gives $B_c=M-1$ for $w_c=0$ and $B_c=w_c-1$ otherwise.
The lists of multiples give~\eqref{eq:T-exact} as well.
\end{proof}

\subsection{Why the binomial sum has exactly one Lucas term per layer}

For nonnegative integers $u,v$, let $u\AND v$ denote their bitwise
binary AND.  For example, $14=(1110)_2$ and $11=(1011)_2$,
so $14\AND11=(1010)_2=10$.

\begin{lemma}[Unique Lucas contribution]\label{lem:Lucas}
Let $0\le\alpha,\beta\le q-1$.  Exactly one integer $i$ gives a
nonzero product in $\F_2$
\[
 \binom{\alpha}{i}\binom{q-1-\alpha}{\beta-i},
\]
namely
\begin{equation}\label{eq:and}
 i=\alpha\AND\beta.
\end{equation}
Consequently,
\begin{equation}\label{eq:S-short}
 S_{r,\alpha_c}(y)=
 \sum_{t=0}^{\nu_c-1}
 y^{\,t-3\left(\alpha_c\AND(B_c+tM)\right)},
 \qquad
 \nu_c=\begin{cases}2,&w_c=0,\\3,&w_c>0.\end{cases}
\end{equation}
\end{lemma}

\begin{proof}
Write $\alpha$ and $\beta$ in $m$ binary positions.
Because $q-1=2^m-1$ has all $m$ positions equal to $1$,
$\alpha$ and $q-1-\alpha$ have complementary binary supports.
Lucas's theorem says that $\binom{\alpha}{i}$ is odd precisely when
every $1$-bit of $i$ is in the support of $\alpha$.
Similarly, $\binom{q-1-\alpha}{\beta-i}$ is odd precisely when every
$1$-bit of $\beta-i$ is in the complementary support.
There can be no binary carry between these disjoint supports; hence
$\beta=i+(\beta-i)$ is the disjoint splitting of the $1$-bits of
$\beta$ into the two complementary supports.  It is unique, and the
first part is exactly $i=\alpha\AND\beta$.

For $w_c=0$, the relevant lower binomial arguments
$\beta_t=B_c+tM$ are $M-1$ and $2M-1$.
For $w_c>0$ they are $w_c-1$, $M+w_c-1$, $2M+w_c-1$.
All lie in $[0,q-1]$, since $q-1=3M-2$.
Thus the unique-term statement applies to each $t$ in~\eqref{eq:S-definition},
and yields~\eqref{eq:S-short}.
\end{proof}

\section{The first two indices: reduction to seventh roots}

Because $m\ge9$, the identity $3M=2^m+1$ implies
\begin{equation}\label{eq:M-residues}
 M\equiv3\pmod4,\qquad
 M\equiv11\pmod{16},\qquad
 M\equiv43\pmod{64}.
\end{equation}
Indeed, $3M\equiv1\pmod{2^k}$ for $k\le m$, and $3^{-1}$ modulo
$4,16,64$ is $3,11,43$, respectively.

\subsection{The four trinomials for \texorpdfstring{$\alpha=2$}{alpha=2}}

For $c=1$ we have $\alpha_1=2$.  If $x\ne0$, then
$B_1=x-1$ and
\[
 S_{r,2}(y)=y^{-3i_0}+y^{1-3i_1}+y^{2-3i_2},
 \quad i_t=2\AND(x-1+tM).
\]
Since $2=(10)_2$, only the bit of value $2$ is tested.
Using $M\equiv3\pmod4$, we obtain the following complete table.

\begin{table}[htbp]
\centering\small
\caption{The four possibilities for $S_{r,2}(y)$ when $x\ne0$.}
\label{tab:P}
\begin{tabular}{c c l}
\toprule
$x\bmod4$ & $(i_0,i_1,i_2)$ & $S_{r,2}(y)$ \\
\midrule
$0$ & $(2,2,0)$ & $y^{-6}(1+y+y^8)$ \\
$1$ & $(0,2,2)$ & $y^{-5}(1+y+y^5)$ \\
$2$ & $(0,0,2)$ & $y^{-4}(1+y^4+y^5)$ \\
$3$ & $(2,0,0)$ & $y^{-6}(1+y^7+y^8)$ \\
\bottomrule
\end{tabular}
\end{table}

Write
\begin{equation}\label{eq:four-P}
 \begin{aligned}
 P_0(Y)&=1+Y+Y^8,&P_1(Y)&=1+Y+Y^5,\\
 P_2(Y)&=1+Y^4+Y^5,&P_3(Y)&=1+Y^7+Y^8.
 \end{aligned}
\end{equation}
Since $y\ne0$, the vanishing of $S_{r,2}(y)$ in the trinomial case
is equivalent to $P_i(y)=0$ for one of these four polynomials.

\subsection{The six trinomials for \texorpdfstring{$\alpha=8$}{alpha=8}}

For $c=3$ we have $\alpha_3=8$.  In its trinomial case, put
$b=B_3\bmod16$.  Since $8=(1000)_2$, the value of
$i_t=8\AND(B_3+tM)$ depends only on $b+11t\pmod{16}$.
One obtains:

\begin{table}[htbp]
\centering\small
\caption{All $16$ residues for the trinomial $S_{r,8}(y)$.}
\label{tab:H-pattern}
\begin{tabular}{c c c}
\toprule
$b\bmod16$ & $(i_0,i_1,i_2)$ & monomial-free polynomial \\
\midrule
$0,1$ & $(0,8,0)$ & $H_6$ \\
$2,3,4$ & $(0,8,8)$ & $H_2$ \\
$5,6,7$ & $(0,0,8)$ & $H_3$ \\
$8,9$ & $(8,0,8)$ & $H_4$ \\
$10,11,12$ & $(8,0,0)$ & $H_5$ \\
$13,14,15$ & $(8,8,0)$ & $H_1$ \\
\bottomrule
\end{tabular}
\end{table}

Here
\begin{equation}\label{eq:six-H}
\begin{aligned}
 H_1(Y)&=1+Y+Y^{26}, & H_2(Y)&=1+Y+Y^{23},\\
 H_3(Y)&=1+Y^{22}+Y^{23}, & H_4(Y)&=1+Y^2+Y^{25},\\
 H_5(Y)&=1+Y^{25}+Y^{26}, & H_6(Y)&=1+Y^{23}+Y^{25}.
\end{aligned}
\end{equation}
For example, if $b\equiv13\pmod{16}$ then
$(i_0,i_1,i_2)=(8,8,0)$ and
\[
 S_{r,8}(y)=y^{-24}+y^{-23}+y^2=y^{-24}H_1(y).
\]

\subsection{All \texorpdfstring{$24$}{24} common factors and the binomial exceptions}

Put $Q(Y)=Y^2+Y+1$.  Euclid's algorithm in $\F_2[Y]$ gives
Table~\ref{tab:gcd}, recording every pair, not merely the two
exceptional pairs.  An executable verification is included in
Appendix~\ref{app:certificate}.

\begin{table}[htbp]
\centering
\caption{The $24$ gcds $\gcd(P_i,H_j)$ over $\F_2[Y]$;
$Q=Y^2+Y+1$.}
\label{tab:gcd}
\begin{tabular}{c cccccc}
\toprule
 & $H_1$ & $H_2$ & $H_3$ & $H_4$ & $H_5$ & $H_6$ \\
\midrule
$P_0$ & $Q$ & $Q$ & $Q$ & $Q$ & $Q$ & $Q$ \\
$P_1$ & $P_1$ & $Q$ & $Q$ & $Q$ & $Q$ & $Q$ \\
$P_2$ & $Q$ & $Q$ & $Q$ & $Q$ & $P_2$ & $Q$ \\
$P_3$ & $Q$ & $Q$ & $Q$ & $Q$ & $Q$ & $Q$ \\
\bottomrule
\end{tabular}
\end{table}

The two exceptional entries can also be seen without a gcd program.
Modulo $P_1$, one has $Y^5=Y+1$, whence
\[
 Y^{25}=(Y^5)^5=(Y+1)^5
 \equiv Y^5+Y^4+Y+1\equiv Y^4,
\]
and therefore $Y^{26}\equiv Y+1$.  Hence $P_1\mid H_1$.
Taking reciprocal polynomials shows that $P_2\mid H_5$.
Moreover,
\begin{equation}\label{eq:factorP}
\begin{aligned}
 P_1(Y)&=(Y^2+Y+1)(Y^3+Y^2+1),\\
 P_2(Y)&=(Y^2+Y+1)(Y^3+Y+1).
\end{aligned}
\end{equation}

We also need to check the possibility of two-term sums.
If $S_{r,2}$ is a binomial, then $x=0$, so $S_{r,8}$ is also
binomial.  Formula~\eqref{eq:S-short} gives
\[
 S_{r,2}(y)=y^{-6}+y,\qquad
 S_{r,8}(y)=y^{-24}+y.
\]
Their simultaneous vanishing implies $y^7=y^{25}=1$ and hence $y=1$.
If $S_{r,2}$ is a trinomial but $S_{r,8}$ is a binomial,
the second equation gives $y^{25}=1$.
However, $\ord(y)$ divides $q^2-1=4^m-1$, and because $m$ is odd,
\[
 4^m-1\equiv(-1)^m-1\equiv3\pmod5.
\]
Thus $\gcd(25,q^2-1)=1$, so $y=1$.
This is impossible for a three-term sum in characteristic two,
since $S_{r,2}(1)=1+1+1=1$.

We have proved the following key lemma.

\begin{lemma}[Reduction to seventh roots]\label{lem:seventh}
If $S_{r,2}(y)=S_{r,8}(y)=0$ and $y^3\ne1$, then precisely one of
\begin{equation}\label{eq:two-cubics}
 y^3+y+1=0,\qquad y^3+y^2+1=0
\end{equation}
holds.  In either case $y\in\F_8^*$ has multiplicative order $7$.
\end{lemma}

\begin{proof}
The binomial possibilities have just been excluded.
If both sums are trinomials, $y$ is a common root of some $P_i,H_j$.
Table~\ref{tab:gcd} shows that either $Q(y)=0$ or $P_1(y)=0$
or $P_2(y)=0$.  The first possibility gives $y^3=1$, contrary
to the hypothesis.  Factoring the latter two polynomials as
in~\eqref{eq:factorP} gives~\eqref{eq:two-cubics}.
Each cubic in~\eqref{eq:two-cubics} has no root in $\F_2$ and hence
is irreducible.  Its nonzero roots lie in $\F_8^*$, a cyclic group
of prime order $7$.  The roots are not $1$, so their order is $7$.
They cannot satisfy both cubics, since subtracting the equations
would give $y^2+y=0$, which is incompatible with either cubic.
\end{proof}

\section{Fano-plane relations and the six-bit table}

Suppose from now on, for contradiction, that all seven sums
in~\eqref{eq:seven-indices} vanish but $y^3\ne1$.
By Lemma~\ref{lem:seventh}, $y$ is a primitive seventh root.
We use the terminology
\begin{equation}\label{eq:type}
 \begin{array}{ll}
 \text{type }+:&y^3+y+1=0,\\
 \text{type }-:&y^3+y^2+1=0.
 \end{array}
\end{equation}

\subsection{Reduction to six binary positions}

Set
\begin{equation}\label{eq:theta-rho}
 \theta=\frac{x}{M}\in[0,1),\qquad \rho=x\pmod{64},
\end{equation}
where $\rho$ is always represented by an integer in $\{0,\ldots,63\}$.
For each $c\in C$ put $k_c=\lfloor c\theta\rfloor$.
If $c\theta\notin\Z$, then $w_c=cx-k_cM$ lies in $\{1,\ldots,M-1\}$,
so~\eqref{eq:B-exact} and~\eqref{eq:M-residues} yield
\begin{equation}\label{eq:b-formula}
 b_c:=B_c\pmod{64}
 \equiv c\rho-43k_c-1\pmod{64}.
\end{equation}
If $c\theta\in\Z$, the sum is instead a binomial, with
\begin{equation}\label{eq:B-bin-mod}
 B_c\equiv M-1\equiv42\pmod{64}.
\end{equation}
Since $\alpha_c=3c-1\le38<64$, the binary AND with $\alpha_c$
uses only the lowest six bits of $B_c+tM$.  Thus, in the
trinomial case, the exponents may be reduced modulo $7$ as
\begin{equation}\label{eq:e}
 e_t\equiv t-3\left(\alpha_c\AND\bigl((b_c+43t)\bmod64\bigr)\right)
 \pmod7,\quad t=0,1,2.
\end{equation}
The vanishing condition is exactly
\begin{equation}\label{eq:3sum}
 y^{e_0}+y^{e_1}+y^{e_2}=0.
\end{equation}

\subsection{Why the exponent sets are translates of two triples}

\begin{lemma}[The seven additive lines]\label{lem:fano}
Let $y\in\F_8^*$ have order $7$.
For three integers $e_0,e_1,e_2$, the equality~\eqref{eq:3sum}
holds if and only if the residues $e_0,e_1,e_2$ are distinct and,
for some $h\in\Z/7\Z$,
\begin{equation}\label{eq:fano}
 \{e_0,e_1,e_2\}\equiv
 \begin{cases}
 h+\{0,1,3\}\pmod7,&\text{type }+,\\
 h+\{0,2,3\}\pmod7,&\text{type }-.
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
For type $+$, the defining equation is $1+y+y^3=0$.
Multiplying by $y^h$ gives $y^h+y^{h+1}+y^{h+3}=0$,
which proves sufficiency of the seven translates of $\{0,1,3\}$.
Similarly, type $-$ gives the seven translates of $\{0,2,3\}$.

For necessity, if two of the three exponents agree modulo $7$,
their two equal powers cancel in characteristic two and the remaining
nonzero power cannot vanish.  Hence all three powers are distinct.
In $\F_8$, each unordered pair of distinct nonzero elements $a,b$
uniquely determines the zero-sum triple $\{a,b,a+b\}$.
There are $\binom72=21$ pairs, and every triple contains three
pairs, so there are exactly $21/3=7$ zero-sum triples.
The seven translates above are distinct (a nonzero translation
of $\Z/7\Z$ cannot stabilize a three-element subset), so they
exhaust all possibilities.
\end{proof}

For reference, the type $+$ lines are
\begin{equation}\label{eq:plus-lines}
 \begin{gathered}
 \{0,1,3\},\{1,2,4\},\{2,3,5\},\{3,4,6\},\\
 \{0,4,5\},\{1,5,6\},\{0,2,6\},
 \end{gathered}
\end{equation}
whereas the type $-$ lines are
\begin{equation}\label{eq:minus-lines}
 \begin{gathered}
 \{0,2,3\},\{1,3,4\},\{2,4,5\},\{3,5,6\},\\
 \{0,4,6\},\{0,1,5\},\{1,2,6\}.
 \end{gathered}
\end{equation}
These are the seven lines of the additive Fano plane of $\F_8$.

\subsection{Derivation and complete statement of the residue table}

For each $c\in C$, let $\calR_c^+$ (respectively $\calR_c^-$)
denote the set of residues $b_c\bmod64$ for which the trinomial
vanishes at a type $+$ (respectively type $-$) seventh root.
Equations~\eqref{eq:e} and~\eqref{eq:fano} make this a finite test
of $64$ residues for each $c$.
For a set $A\subseteq\Z/64\Z$, the notation
$A+d\Z_{64}$ means all residues congruent modulo $d$ to some
member of $A$.

\begin{table}[htbp]
\centering\small
\caption{Complete permissible trinomial residues $b_c\pmod{64}$.}
\label{tab:residues}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{c >{\raggedright\arraybackslash}p{0.38\textwidth} >{\raggedright\arraybackslash}p{0.38\textwidth}}
\toprule
$c$ & $\calR_c^+$ & $\calR_c^-$ \\
\midrule
$1$ & $1+4\Z_{64}$ & $4\Z_{64}$ \\
$3$ & $\{10,11,12\}+16\Z_{64}$ & $\{13,14,15\}+16\Z_{64}$ \\
$5$ & $\{10,12,14\}+16\Z_{64}$ & $\{11,13,15\}+16\Z_{64}$ \\
$7$ & $\{9,16,18,19\}+32\Z_{64}$ & $\{0,22,23,25\}+32\Z_{64}$ \\
$9$ & $\{1,7,9,11,13,16,19\}+32\Z_{64}$ & $\{0,2,8,22,25,28,30\}+32\Z_{64}$ \\
$11$ & $\{32,33,\ldots,41\}$ & $\{0,1,\ldots,9\}$ \\
$13$ & $\{0,8,13,15,38,49,58,60\}$ & $\{3,26,28,33,41,45,47,56\}$ \\
\bottomrule
\end{tabular}
\end{table}

Here are three hand-checkable examples.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item \emph{$c=1$.}
Here $\alpha_1=2$ and $43\equiv3\pmod4$.  For
$b_1\equiv0,1,2,3\pmod4$, respectively, the triples
$(e_0,e_1,e_2)\pmod7$ are
\[
 (0,2,3),\qquad(0,1,3),\qquad(1,1,2),\qquad(1,2,2).
\]
Thus $\calR_1^+=1+4\Z_{64}$ and $\calR_1^-=4\Z_{64}$.

\item \emph{$c=3$.}
Here $\alpha_3=8$ and only $b_3\pmod{16}$ matters.
The six groups of $b_3$ in Table~\ref{tab:H-pattern} give the
exponent triples
\[
 (0,5,2),\ (0,5,6),\ (0,1,6),\ (4,1,6),\ (4,1,2),\ (4,5,2).
\]
Only the fifth group is a type $+$ line:
$\{4,1,2\}=1+\{0,1,3\}$.
Only the sixth group is a type $-$ line:
$\{4,5,2\}=2+\{0,2,3\}$.
This gives the second row of Table~\ref{tab:residues}.

\item \emph{$c=13$, one entry.}
Here $\alpha_{13}=38$.  If $b_{13}=0$, the three
six-bit inputs $b_{13}+43t\pmod{64}$ are $0,43,22$.
Their ANDs with $38$ are $0,34,6$, so
\[
 (e_0,e_1,e_2)=(0,1-3\cdot34,2-3\cdot6)
 \equiv(0,4,5)\pmod7.
\]
Since $\{0,4,5\}=4+\{0,1,3\}$, the residue $b_{13}=0$ belongs
to $\calR_{13}^+$.  The other entries are obtained by the same
six-bit calculation, as verified in Appendix~\ref{app:certificate}.
\end{enumerate}

Notice that the seven residues $b_c$ in Table~\ref{tab:residues}
are \emph{not independent}: by~\eqref{eq:b-formula}, all depend on
the same pair $(\theta,\rho)$.  This dependence drives the elimination.

\section{Elimination of the nonboundary carry states}

We first assume that
\begin{equation}\label{eq:open-assumption}
 c\theta\notin\Z \quad\text{for every }c\in C.
\end{equation}
Equivalently, $\theta$ is not any breakpoint $j/c$ with
$0\le j\le c$ and $c\in C$.
Hence all seven sums under consideration are trinomials, so
Table~\ref{tab:residues} applies without exception.

\subsection{Deriving the four surviving regions}

Since $0\le\theta<1$, we have $k_1=0$, and therefore
\begin{equation}\label{eq:b-first-three}
 b_1\equiv\rho-1,\qquad
 b_3\equiv3\rho-43k_3-1,\qquad
 b_5\equiv5\rho-43k_5-1\pmod{64}.
\end{equation}
The $c=1$ row of Table~\ref{tab:residues} gives
\begin{equation}\label{eq:rho-mod4}
 \rho\equiv
 \begin{cases}
 2\pmod4,&\text{type }+,\\
 1\pmod4,&\text{type }-.
 \end{cases}
\end{equation}
Now $k_3=\lfloor3\theta\rfloor\in\{0,1,2\}$.
For $c=3$ only reduction modulo $16$ is needed, and
$43\equiv11\pmod{16}$ gives
\[
 b_3\equiv3\rho-11k_3-1\pmod{16}.
\]
Checking $\rho=2,6,10,14\pmod{16}$ for type $+$ and
$\rho=1,5,9,13\pmod{16}$ for type $-$ yields:

\begin{table}[htbp]
\centering
\caption{Survivors after imposing $c=1,3$; an empty entry means no residue survives.}
\label{tab:c3-survivors}
\begin{tabular}{c c c c}
\toprule
$k_3$ & interval for $\theta$ & type $+$: $\rho\pmod{16}$ & type $-$: $\rho\pmod{16}$ \\
\midrule
$0$ & $(0,\tfrac13)$ & none & $5$ \\
$1$ & $(\tfrac13,\tfrac23)$ & $2$ & $9$ \\
$2$ & $(\tfrac23,1)$ & $6$ & none \\
\bottomrule
\end{tabular}
\end{table}

To illustrate: for type $+$ and $k_3=1$, the four possible
values $\rho\equiv2,6,10,14\pmod{16}$ give
$3\rho-12\equiv10,6,2,14\pmod{16}$.
Only $10$ lies in $\{10,11,12\}$, so $\rho\equiv2\pmod{16}$.

Next $k_5=\lfloor5\theta\rfloor$, where $k_5=j$
corresponds to the open interval $(j/5,(j+1)/5)$.
The $c=5$ condition is
\begin{equation}\label{eq:b5-mod16}
 b_5\equiv5\rho-11k_5-1\pmod{16},\qquad
 \begin{cases}
 b_5\in\{10,12,14\},&\text{type }+,\\
 b_5\in\{11,13,15\},&\text{type }-.
 \end{cases}
\end{equation}
For each of the four nonempty entries in
Table~\ref{tab:c3-survivors}, testing the compatible $k_5$'s
leaves just the rows below.  The displayed $b_5$ values are reduced
modulo $16$.

\begin{table}[htbp]
\centering\small
\caption{All survivors after $c=1,3,5$: the carry indices and resulting intervals.}
\label{tab:four}
\begin{tabular}{c cc c c c}
\toprule
Type & $k_3$ & $k_5$ & interval for $\theta$ & $\rho\pmod{16}$ & $b_5\pmod{16}$ \\
\midrule
$+$ & 1 & 1 & $(\tfrac13,\tfrac25)$ & 2 & 14 \\
$+$ & 2 & 3 & $(\tfrac23,\tfrac45)$ & 6 & 12 \\
$-$ & 0 & 1 & $(\tfrac15,\tfrac13)$ & 5 & 13 \\
$-$ & 1 & 3 & $(\tfrac35,\tfrac23)$ & 9 & 11 \\
\bottomrule
\end{tabular}
\end{table}

For example, in the first row, $\rho\equiv2\pmod{16}$ gives
$b_5\equiv9-11k_5\pmod{16}$.  Of the compatible values
$k_5=1,2,3$, only $k_5=1$ gives a permitted type $+$ residue
($14$), and
\[
 (\tfrac13,\tfrac23)\cap(\tfrac15,\tfrac25)
 =(\tfrac13,\tfrac25).
\]
The other three rows follow by exactly the same calculation.

Because we ultimately work modulo $64$, each class modulo $16$
corresponds to four residues.  Thus Table~\ref{tab:four} is
precisely the following table.

\begin{table}[htbp]
\centering
\caption{The four nonboundary states after $c=1,3,5$.}
\label{tab:table2}
\begin{tabular}{c c l}
\toprule
Type & interval for $\theta$ & possible $\rho\pmod{64}$ \\
\midrule
$+$ & $(\tfrac13,\tfrac25)$ & $\{2,18,34,50\}$ \\
$+$ & $(\tfrac23,\tfrac45)$ & $\{6,22,38,54\}$ \\
$-$ & $(\tfrac15,\tfrac13)$ & $\{5,21,37,53\}$ \\
$-$ & $(\tfrac35,\tfrac23)$ & $\{9,25,41,57\}$ \\
\bottomrule
\end{tabular}
\end{table}

We now eliminate these four regions.  Each numerical residue below
is obtained from~\eqref{eq:b-formula}, and the permissible residues
are given in Table~\ref{tab:residues}.

\subsection{Eliminating the type-plus regions}

\paragraph{First region: \texorpdfstring{$1/3<\theta<2/5$}{1/3<theta<2/5}.}
Here $k_7=\lfloor7\theta\rfloor=2$ and
$\rho\in\{2,18,34,50\}$.  The four values of $b_7\pmod{32}$ are
\[
 \begin{array}{c|rrrr}
 \rho&2&18&34&50\\\hline
 b_7\pmod{32}&23&7&23&7
 \end{array}.
\]
But the type $+$ row for $c=7$ allows only
$\{9,16,18,19\}\pmod{32}$, so this region is empty.

\paragraph{Second region: \texorpdfstring{$2/3<\theta<4/5$}{2/3<theta<4/5}.}
Initially $\rho\in\{6,22,38,54\}$.  The carry $k_7$ changes at
$\theta=5/7$.  If $2/3<\theta<5/7$, then $k_7=4$, and
\[
 (b_7\bmod32)_{\rho=6,22,38,54}=(29,13,29,13).
\]
None is permitted, so this subinterval is empty.

For $5/7<\theta<4/5$, one has $k_7=5$, giving
\begin{equation}\label{eq:plus-c7}
 \begin{array}{c|rrrr}
 \rho&6&22&38&54\\\hline
 b_7\pmod{32}&18&2&18&2
 \end{array}
 \quad\Longrightarrow\quad\rho\in\{6,38\}.
\end{equation}
The next carry $k_9$ changes at $\theta=7/9$.
For $5/7<\theta<7/9$, $k_9=6$ and
\[
 (b_9\bmod32)_{\rho=6,38}=(19,19),
\]
which is permitted for both residues.  For $7/9<\theta<4/5$,
$k_9=7$ and the two values are $(8,8)\pmod{32}$, so both are
excluded.

It remains to treat $5/7<\theta<7/9$.
The carry $k_{11}$ changes at $\theta=8/11$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.5em]
\item If $5/7<\theta<8/11$, then $k_{11}=7$.
For $\rho=6,38$ formula~\eqref{eq:b-formula} gives
$(b_{11}\bmod64)=(20,52)$, outside
$\calR_{11}^+=\{32,\ldots,41\}$.  Hence this interval is empty.
\item If $8/11<\theta<7/9$, then $k_{11}=8$, giving
$(b_{11}\bmod64)=(41,9)$.  This keeps only $\rho=6$.
Here $k_{13}=9$ or $10$, depending on whether
$\theta<10/13$ or $\theta>10/13$.  In either case,
\[
 b_{13}\equiv13\cdot6-43k_{13}-1
 \equiv\begin{cases}10,&k_{13}=9,\\31,&k_{13}=10\end{cases}
 \pmod{64}.
\]
Neither $10$ nor $31$ belongs to
$\calR_{13}^+=\{0,8,13,15,38,49,58,60\}$.
Thus this interval is empty as well.
\end{enumerate}
We conclude that \emph{both} type $+$ regions are impossible.

\subsection{Eliminating the type-minus regions}

\paragraph{First region: \texorpdfstring{$1/5<\theta<1/3$}{1/5<theta<1/3}.}
Initially $\rho\in\{5,21,37,53\}$.  The carry $k_7$ changes at
$2/7$.  If $2/7<\theta<1/3$, then $k_7=2$ and
\[
 (b_7\bmod32)_{\rho=5,21,37,53}=(12,28,12,28),
\]
none of which is permitted by
$\calR_7^-=\{0,22,23,25\}+32\Z_{64}$.
If $1/5<\theta<2/7$, then $k_7=1$ and
\[
 (b_7\bmod32)_{\rho=5,21,37,53}=(23,7,23,7),
 \qquad\rho\in\{5,37\}.
\]
The carry $k_9$ changes at $2/9$.
For $1/5<\theta<2/9$, one has $k_9=1$ and
$(b_9\bmod32)_{\rho=5,37}=(1,1)$,
which is outside the permitted set
$\{0,2,8,22,25,28,30\}$.
Thus there is no solution there.
For $2/9<\theta<2/7$, one has $k_9=2$ and
$(b_9\bmod32)_{\rho=5,37}=(22,22)$, so both remain.

The carry $k_{11}$ changes at $3/11$ inside this interval.
If $3/11<\theta<2/7$, then $k_{11}=3$ and
$(b_{11}\bmod64)_{\rho=5,37}=(53,21)$, neither of which belongs to
$\calR_{11}^-=\{0,1,\ldots,9\}$.
If $2/9<\theta<3/11$, then $k_{11}=2$ and
$(b_{11}\bmod64)_{\rho=5,37}=(32,0)$, so only $\rho=37$ remains.
For this last residue,
\[
 b_{13}\equiv13\cdot37-43k_{13}-1\pmod{64}.
\]
Here $k_{13}=2$ or $3$, according as
$\theta<3/13$ or $\theta>3/13$; consequently
\[
 b_{13}\equiv10\ \text{or}\ 31\pmod{64}.
\]
Neither value lies in
$\calR_{13}^-=\{3,26,28,33,41,45,47,56\}$.
Hence the first type $-$ region is impossible.

\paragraph{Second region: \texorpdfstring{$3/5<\theta<2/3$}{3/5<theta<2/3}.}
Here $k_7=4$ and $\rho\in\{9,25,41,57\}$.
The values of $b_7\pmod{32}$ are $(18,2,18,2)$, none of which
lies in $\{0,22,23,25\}$.  This last region is therefore empty.

We have proved the following conclusion.
\begin{proposition}[No nonboundary seventh-root solutions]\label{prop:open}
Under~\eqref{eq:open-assumption}, it is impossible for all seven
sums~\eqref{eq:seven-indices} to vanish at a primitive seventh root
of either type.
\end{proposition}

\section{Elimination of the boundary carry states}

The previous section assumed that every $c\theta$ was nonintegral.
We now remove that restriction.  Suppose that
\begin{equation}\label{eq:boundary-fraction}
 \theta=\frac{x}{M}=\frac jd\in[0,1)
\end{equation}
is a breakpoint in lowest terms.
Because $dx=jM$ and $\gcd(j,d)=1$, Euclid's lemma gives $d\mid M$.
Since the breakpoint is $j'/c$ for some $c\in C$, the reduced
denominator $d$ also divides one of the integers in $C$.
Therefore
\[
 d\in\{1,3,5,7,9,11,13\}.
\]

\begin{lemma}[Possible breakpoint denominators]\label{lem:denominators}
Under the hypotheses $m\ge9$ odd and $3\mid m$, any breakpoint
that can arise from $x/M$ has reduced denominator
\begin{equation}\label{eq:possible-d}
 d\in\{1,3,9,11\}.
\end{equation}
\end{lemma}

\begin{proof}
If $d\mid M$, then $2^m=3M-1\equiv-1\pmod d$.
For $d=5$, the multiplicative order of $2\pmod5$ is $4$,
and $2^m=-1\pmod5$ would require $m\equiv2\pmod4$,
contrary to $m$ odd.
For $d=7$, the powers of $2$ are $1,2,4\pmod7$ and never $-1$.
For $d=13$, the order of $2$ is $12$ and $2^6\equiv-1\pmod{13}$;
thus $2^m\equiv-1\pmod{13}$ would require
$m\equiv6\pmod{12}$, again impossible for odd $m$.
Consequently $d\notin\{5,7,13\}$, proving~\eqref{eq:possible-d}.
\end{proof}

\subsection{The boundary residue \texorpdfstring{$\rho$}{rho} is determined}

For $d\in\{1,3,9,11\}$, the integer $d$ is odd and therefore
invertible modulo $64$.  Reducing $dx=jM$ modulo $64$ gives
\begin{equation}\label{eq:boundary-rho}
 \boxed{\rho\equiv43j\,d^{-1}\pmod{64}.}
\end{equation}
The inverses for $d=1,3,9,11$ are $1,43,57,35$, respectively.
For example, $\theta=2/9$ gives
$\rho\equiv43\cdot2\cdot57\equiv38\pmod{64}$.

For $\theta>0$ we have $c=1$ in the trinomial case, and thus
Table~\ref{tab:residues} imposes
\begin{equation}\label{eq:boundary-first-filter}
 \rho\equiv
 \begin{cases}
 2\pmod4,&\text{type }+,\\
 1\pmod4,&\text{type }-.
 \end{cases}
\end{equation}
Using~\eqref{eq:boundary-rho}, this produces the short list
in Table~\ref{tab:boundary}.
For instance, when $d=11$, equation~\eqref{eq:boundary-rho}
becomes $\rho\equiv33j\pmod{64}$, hence $\rho\equiv j\pmod4$.
For type $+$ this allows $j=2,6,10$; for type $-$ it
allows $j=1,5,9$.
The cases $d=3$ and $d=9$ are just as elementary.

The point $\theta=0$ needs a special comment: then $x=0$, and
$S_{r,2}(y)=y^{-6}+y=0$ for any primitive seventh root $y$.
Thus it survives the first filter for both types, despite being
binomial rather than trinomial.

\begin{table}[htbp]
\centering\small
\caption{All boundary states surviving $c=1$, and their $c=3$ data.
For a trinomial entry, $b_3$ is shown modulo $64$.}
\label{tab:boundary}
\begin{tabular}{c c r l}
\toprule
Type & $\theta$ & $\rho$ & $c=3$ value \\
\midrule
$+$ & $0$ & 0 & binomial: $B_3\equiv42$ \\
$+$ & $2/11$ & 2 & $b_3\equiv5$ \\
$+$ & $2/9$ & 38 & $b_3\equiv49$ \\
$+$ & $6/11$ & 6 & $b_3\equiv38$ \\
$+$ & $2/3$ & 50 & binomial: $B_3\equiv42$ \\
$+$ & $10/11$ & 10 & $b_3\equiv7$ \\
\midrule
$-$ & $0$ & 0 & binomial: $B_3\equiv42$ \\
$-$ & $1/11$ & 33 & $b_3\equiv34$ \\
$-$ & $1/3$ & 57 & binomial: $B_3\equiv42$ \\
$-$ & $5/11$ & 37 & $b_3\equiv3$ \\
$-$ & $7/9$ & 5 & $b_3\equiv56$ \\
$-$ & $9/11$ & 41 & $b_3\equiv36$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Excluding the remaining boundary states with \texorpdfstring{$c=3$}{c=3}}

For every trinomial entry in Table~\ref{tab:boundary}, one has
$k_3=\lfloor3\theta\rfloor$ and
$b_3\equiv3\rho-43k_3-1\pmod{64}$.
The four type $+$ entries give
\[
 b_3\equiv5,49,38,7\pmod{64},
 \quad b_3\bmod16\in\{5,1,6,7\},
\]
whereas $\calR_3^+$ requires $b_3\bmod16\in\{10,11,12\}$.
Likewise, the four type $-$ entries give
\[
 b_3\equiv34,3,56,36\pmod{64},
 \quad b_3\bmod16\in\{2,3,8,4\},
\]
whereas $\calR_3^-$ requires $\{13,14,15\}\pmod{16}$.
Thus all eight trinomial entries are excluded.

The only remaining distinct boundary values are
$\theta=0,1/3,2/3$, for which $3\theta\in\Z$.
The corresponding $c=3$ sums are binomials with
\[
 B_3\equiv42\pmod{64},\qquad
 B_3+M\equiv21\pmod{64}.
\]
Since $\alpha_3=8$, the two Lucas indices are
\[
 i_0=8\AND42=8,\qquad i_1=8\AND21=0.
\]
Thus the exponents are $-24$ and $1$.
For a primitive seventh root, these are $4$ and $1$ modulo $7$,
which are distinct, and two nonzero powers of a characteristic-two
field cannot add to zero unless they agree.
Equivalently, $y^{-24}+y=0$ would imply $y^{25}=1$, incompatible
with $\ord(y)=7$.

\begin{proposition}[No boundary seventh-root solutions]\label{prop:boundary}
No breakpoint $\theta=x/M$ can satisfy all seven
vanishing conditions~\eqref{eq:seven-indices} at a primitive seventh
root of either type.
\end{proposition}

\section{Proof of the theorems}

\begin{proof}[Proof of Theorem~\ref{thm:seven}]
Assume~\eqref{eq:seven-indices}.  Suppose, for contradiction, that
$y^3\ne1$.  Lemma~\ref{lem:seventh} then forces $y$ to have
order $7$ and to be of type $+$ or type $-$.
The number $\theta=x/M$ is either a breakpoint or is not.
Proposition~\ref{prop:open} rules out the nonboundary case;
Proposition~\ref{prop:boundary} rules out the boundary case.
Both possibilities give a contradiction.  Therefore $y^3=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:conjecture}]
The hypotheses of Theorem~\ref{thm:conjecture} include the
seven indices in~\eqref{eq:seven-indices}.  Apply
Theorem~\ref{thm:seven}.
\end{proof}

\begin{remark}
For $m\ge9$, the only congruence about $M$ needed for the final
elimination is $M\equiv43\pmod{64}$.  The reduction is thus
uniform in the original field size, and the remaining checks
are exact calculations on six binary digits.  The proof uses
finite enumerations as explicit certificates, not a numerical
search over arbitrarily large finite fields.
\end{remark}

\appendix
\section{Reproducible finite certificates in SageMath}\label{app:certificate}

For completeness, the short SageMath code below verifies
Tables~\ref{tab:gcd} and~\ref{tab:residues}, then checks every
open carry cell and every arithmetically possible boundary.
It uses integer modular arithmetic and exact rational arithmetic;
no floating-point comparisons are involved.
The code is supplementary to the case-by-case elimination in
Sections~5--6.

\subsection*{A.1. The \texorpdfstring{$24$}{24} polynomial gcds}

\begin{lstlisting}
R.<Y> = PolynomialRing(GF(2))
P = [1+Y+Y^8, 1+Y+Y^5, 1+Y^4+Y^5, 1+Y^7+Y^8]
H = [1+Y+Y^26, 1+Y+Y^23, 1+Y^22+Y^23,
     1+Y^2+Y^25, 1+Y^25+Y^26, 1+Y^23+Y^25]
Q = Y^2+Y+1
for i in range(4):
    for j in range(6):
        expected = P[1] if (i, j) == (1, 0) else (
                   P[2] if (i, j) == (2, 4) else Q)
        assert gcd(P[i], H[j]) == expected
assert P[1] == Q * (Y^3+Y^2+1)
assert P[2] == Q * (Y^3+Y+1)
\end{lstlisting}

\subsection*{A.2. The six-bit residue table and all carry states}

The predicate \texttt{zero} uses Lemma~\ref{lem:fano} for three
terms and equality of the two exponent classes for two terms.
The last loops cover all the breakpoints $j/c$, all the open
intervals between consecutive breakpoints, and both root types.

\begin{lstlisting}
from fractions import Fraction
C = (1, 3, 5, 7, 9, 11, 13)
BASE = {'+': (0, 1, 3), '-': (0, 2, 3)}
LINES = {t: {frozenset((h+a) % 7 for a in base)
             for h in range(7)}
         for t, base in BASE.items()}

def zero(c, b, typ, n=3):
    A = 3*c-1
    e = [(t-3*(A & ((b+43*t) % 64))) % 7
         for t in range(n)]
    if n == 2:
        return e[0] == e[1]
    return len(set(e)) == 3 and frozenset(e) in LINES[typ]

# Reconstruct Table 1 (all seven rows and both types).
for c in C:
    for typ in ('+', '-'):
        allowed = [b for b in range(64) if zero(c,b,typ)]
        print(c,typ,allowed)

# Each open cell has fixed floor(c*theta), for all c in C.
D = sorted({Fraction(j,c) for c in C for j in range(c+1)})
assert len(D) == 42

def is_survivor(theta, rho, typ):
    for c in C:
        v = c*theta
        if v.denominator == 1:
            b,n = 42,2
        else:
            k = v.numerator // v.denominator
            b,n = (c*rho-43*k-1) % 64,3
        if not zero(c,b,typ,n):
            return False
    return True

for typ in ('+', '-'):
    for a,b in zip(D,D[1:]):
        mid = (a+b)/2
        assert not any(is_survivor(mid,rho,typ)
                       for rho in range(64))
    for theta in D[:-1]:
        d,j = theta.denominator,theta.numerator
        if d not in (1,3,9,11):
            continue                # not realizable as x/M
        rho = (43*j*pow(d,-1,64)) % 64
        assert not is_survivor(theta,rho,typ)
print('All six-bit checks passed.')
\end{lstlisting}

\end{document}